\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\eu}{\phi_{\mathrm E}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pluslog}{\log^{+}}

\begin{document}

\hypersetup{pdftitle={Reciprocal Lucas cubes outside the quadratic field},pdfauthor={Shawn Krisman}}
\title[Reciprocal cubes at Pisot and Salem bases]{The series $\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3$ lies outside
$\QQ(b)$ for every Pisot or Salem number $b$}

\author{Shawn Krisman}


\begin{abstract}
Let $b>1$ be a real algebraic integer whose other conjugates all lie in the closed unit disk. We prove that
$\Xi(b)=\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3$ does not lie in $\QQ(b)$. For integers $b\ge2$ this is the irrationality
theorem of \cite{KriB}. Consequences: for every integer $T\ge3$ the sum of the reciprocal cubes of the sequence
$U_0=0$, $U_1=1$, $U_{n+1}=TU_n-U_{n-1}$ lies outside $\QQ(\sqrt{T^2-4})$, which strengthens the irrationality proved
in \cite{KriL}; in particular $\sum_{n\ge1}F_{2n}^{-3}\notin\QQ(\sqrt5)$. The proof combines the determinants and
the arithmetic estimates of \cite{KriB} with the polynomial normalisation and disk bound that twinheterodox introduced for algebraic bases
\cite{TH623} and used for related Lambert series in \cite{TH639,TH644}.
\end{abstract}

\maketitle

% ===========================================================================
\section{Introduction}
% ===========================================================================

\begin{theorem}\label{thm:main}
Let $b>1$ be a real algebraic integer such that every conjugate of $b$ other than $b$ has modulus at most $1$. Then
\[
\Xi(b)=\sum_{n\ge1}\frac{b^{3n}}{(b^{2n}-1)^3}\notin\QQ(b).
\]
\end{theorem}

The bases in Theorem~\ref{thm:main} are the integers $b\ge2$, the Pisot numbers and the Salem numbers. For integers
$b\ge2$ the statement is the main theorem of \cite{KriB}.

For a real number $T\ge2$ let $U_0(T)=0$, $U_1(T)=1$, $U_{n+1}(T)=TU_n(T)-U_{n-1}(T)$ and
$Z(T)=\sum_{n\ge1}U_n(T)^{-3}$, so that $Z(2)=\zeta(3)$. If $T=\beta+\beta^{-1}$ with $\beta>1$, then
$U_n(T)=(\beta^n-\beta^{-n})/(\beta-\beta^{-1})$ and
\begin{equation}\label{eq:ZXi}
Z(\beta+\beta^{-1})=(\beta-\beta^{-1})^3\,\Xi(\beta).
\end{equation}

\begin{corollary}\label{cor:Z}
\textup{(i)} If $\beta$ is a Pisot or Salem number, then $Z(\beta+\beta^{-1})\notin\QQ(\beta)$.
\textup{(ii)} For every integer $T\ge3$, $Z(T)=\sum_{n\ge1}U_n(T)^{-3}\notin\QQ(\sqrt{T^2-4})$.
\textup{(iii)} For every integer $a\ge1$, $\sum_{n\ge1}F_{2an}^{-3}\notin\QQ(\sqrt5)$, where $F_n$ are the
Fibonacci numbers; and $\sum_{n\ge1}P_{2n}^{-3}\notin\QQ(\sqrt2)$, where $P_n$ are the Pell numbers.
\end{corollary}

Part~(ii) strengthens \cite{KriL}, where $Z(T)\notin\QQ$ was proved for integers $T\ge3$ with a Hankel determinant and
the Galois norm of $\QQ(\sqrt{T^2-4})$. In that proof the unknown value was assumed rational, so that its conjugate is
known; here it is an arbitrary element of the field.

\subsection*{The method} Theorem~\ref{thm:main} is the integer-base proof of \cite{KriB} plus two steps that
twinheterodox introduced in \cite[Lemma~2.1 and \S4]{TH623} and used again in \cite{TH639} and in \cite{TH644}; the last
shows that a conductor-three Lambert series lies outside $\QQ(b)$, upgrading the integer-base theorem of \cite{KriChi}:
\begin{enumerate}
\item the arithmetic saving of \cite{KriB} at the $b$-adic places, valid at every prime base $b=p$, turns the
normalised determinant into a polynomial $P_K(x,X)\in\ZZ[x,X]$ in the base $x$ and the unknown $X$;
\item for fixed $X$ this polynomial is at most $\exp(o(K^3))$ on the closed unit disk.
\end{enumerate}
The real place gives $|P_K(b,\Xi(b))|\le b^{-(\delta+o(1))K^3}$ with the margin $\delta=19/18-C\ge0.004979$ of
\cite{KriB}, the other places cost $o(K^3)$, and the norm of the algebraic integer $h^KP_K(b,\Xi(b))$ gives the
contradiction. The only points to check are that the inputs of \cite{KriB} hold for every real $b>1$ (the real-place
estimates were stated there for $b\ge2$), and the disk bound for our kernel.

\subsection*{Related results} twinheterodox has proved several statements of the form ``$\notin\QQ(b)$ at Pisot and
Salem bases'': $\sum n^2/(b^n-1)\notin\QQ(b)$ \cite{TH623}, the $\QQ(b)$-linear independence of $1$ and
$\sum(b^n-1)^{-j}$, $j=1,2,3$ \cite{TH643}, a weighted reciprocal Lucas sum outside $\QQ(\sqrt5)$ and its
algebraic-base form \cite{TH639}, and the result of \cite{TH644} quoted above. These concern one base. Writing
$Z_j(q)=\sum_dd^{j-1}/(q^d-1)$, one has $8\,\Xi(b)=Z_3(b)-4Z_3(b^2)-Z_1(b)+Z_1(b^2)$ \cite{KriB}, which involves the
two bases $b$ and $b^2$, so Theorem~\ref{thm:main} does not follow from them. For integers $b$, \cite{TH222} proves the
$\QQ$-linear independence of $1$, $\sum_{d\ \mathrm{odd}}1/(b^d-1)$ and $\sum_{d\ \mathrm{odd}}d^2/(b^d-1)$, which
contains the irrationality of $\Xi(b)$. Classical results on reciprocal sums of Fibonacci numbers concern even powers
\cite{DNNS97} or first powers.

% ===========================================================================
\section{Setup and the inputs from \cite{KriB}}
% ===========================================================================

We write the construction of \cite[\S2]{KriB} in the base variable $x$, which stands for $b$ (it is $1/\tau$ in
\cite{KriB}). Fix $K\ge2$ and put
\begin{gather*}
\nu_k=\frac{k(k+1)}{x^{2k+1}-1},\qquad \psi_N=\frac{x^{3N}}{(x^{2N}-1)^3},\qquad S_a=\sum_{N\le a}\psi_N,\\
\lambda_a=2x^a,\qquad x_a=x^{2a},
\end{gather*}
$D_K(s)=\prod_{a=1}^K(1-s/x_a)$, and let $L_X$ be the linear map on the span of the $s^j$ and the
$(1-s/x_a)^{-1}$ with $L_X(s^j)=\nu_j$ and $L_X((1-s/x_a)^{-1})=\lambda_a(X-S_a)$. Define
\[
\Delta_K(x;X)=\det\bigl[L_X(s^{i+j}/D_K)\bigr]_{0\le i,j<K}\in\QQ(x)[X].
\]
Its $X$-degree is at most $K$. For a real $b>1$ put $t=1/b$ and, for $h$ analytic on a neighbourhood of
$|s|\le t^2$, $L(h)=\sum_{n\ge1}t^n[\theta(\theta+1)h](t^{2n})$, $\theta=s\,d/ds$. Then $L(s^j)=\nu_j(b)$ and
$L((1-s/x_a)^{-1})=\lambda_a(\Xi(b)-S_a)$ \cite[Lemma~2.1]{KriB}; the lemma is stated there for integers $b$, but its
proof (summing geometric series) works for every $t\in(0,1)$. So
$\Delta_K(b;\Xi(b))$ is the Hankel determinant of the moments of $L$ against $1/D_K$.

Put $G=G(K)=K^2(K+1)-\frac16K(K+1)(K+2)=\frac56K^3+O(K^2)$, let $b_{K,d}\ge0$ be the exponents of
\cite[Theorem~5.1]{KriB}; for $d=1$ this is $b_{K,1}=c'(K)+K-2$ with $c'(m)=\sum_{j=0}^{m-1}\max(0,m+2-2j)$, so
$b_{K,1}=O(K^2)$. Put
\[
C_K(x)=\prod_{d\ge1}\Phi_d(x)^{b_{K,d}}\in\ZZ[x].
\]
We use the following facts from \cite{KriB}.
\begin{enumerate}
\item[(A)] \emph{Laurent integrality} \cite[Corollary~5.3]{KriB}: $C_K(\tau)\Delta_K(1/\tau;X)\in
\ZZ[\tau^{\pm1}][X]$, in the variable $\tau=1/x$ of \cite{KriB}. Moreover $b_{K,d}=0$ for $d>2K$.
\item[(B)] \emph{The $b$-adic saving} \cite[Proposition~3.1]{KriB}: for every integer $b\ge2$, every prime $p\mid b$
and every $X$-coefficient $c$ of $\Delta_K(x;X)$, $v_p(c(b))\ge G\,v_p(b)$.
\item[(C)] \emph{The size of the exponents} (proof of \cite[Proposition~6.5]{KriB}). We have
\[
\sum_{d\ge2}b_{K,d}\eu(d)\le CK^3+O(K^2\log^2K)\quad\text{with } C\le1.0505756,
\]
and $b_{K,d}\le A_1K^2/d+3$ for $d\ge2$
with an absolute constant $A_1$. With $b_{K,1}=O(K^2)$ this gives $\sum_{d\ge1}b_{K,d}\eu(d)\le CK^3+O(K^2\log^2K)$
and $\sum_db_{K,d}=O(K^2\log K)$. These are statements about integers and do not involve $b$.
\end{enumerate}

% ===========================================================================
\section{Polynomial normalisation}
% ===========================================================================

\begin{lemma}\label{lem:poly}
$P_K(x,X):=x^{-G}C_K(x)\Delta_K(x;X)$ lies in $\ZZ[x,X]$ and has $X$-degree at most $K$.
\end{lemma}

\begin{proof}
Let $c(x)$ be an $X$-coefficient of $\Delta_K(x;X)$. For $d\ge2$ the polynomial $\Phi_d$ is palindromic, so
$\Phi_d(1/x)=x^{-\eu(d)}\Phi_d(x)$, and $\Phi_1(1/x)=-x^{-1}\Phi_1(x)$. Hence $C_K(1/x)=\pm x^{-\deg C_K}C_K(x)$,
and (A) gives $Q(x):=C_K(x)c(x)\in\ZZ[x^{\pm1}]$.

Let $p$ be a prime. The poles of $c$ lie at $x=0$ and at roots of unity \cite[Lemma~2.2]{KriB}, so $c(p)$ is defined,
and by (B) with $b=p$, $v_p(c(p))\ge G$; since $C_K(p)\in\ZZ$, $p^{-G}Q(p)$ is $p$-integral. Write
$x^{-G}Q(x)=\sum_{m\ge-\ell}q_mx^m$ with $q_{-\ell}\ne0$, and suppose $\ell>0$. Choose a prime $p\nmid q_{-\ell}$. Then
$p^\ell\cdot p^{-G}Q(p)\equiv q_{-\ell}\not\equiv0\pmod p$, so $p^{-G}Q(p)$ has $p$-adic valuation $-\ell<0$, a
contradiction. Therefore $x^{-G}Q(x)\in\ZZ[x]$. (This is the argument of \cite[Lemma~2.1]{TH623} and
\cite[Lemma~4]{TH644}.)
\end{proof}

\begin{remark}
The proof of (B) can also be run formally in $\ZZ((x))$, with the order at $x=0$ in place of $v_p$: every estimate
in \cite[\S3]{KriB} is an estimate of $x$-adic orders. This gives $\ord_{x=0}c\ge G$ directly, and since $C_K(0)=\pm1$
it proves Lemma~\ref{lem:poly} again. We use the argument above because it needs only the statement of
\cite[Proposition~3.1]{KriB}.
\end{remark}

% ===========================================================================
\section{The real place}
% ===========================================================================

\begin{proposition}\label{prop:real}
Let $b>1$ be real. Then
\begin{enumerate}
\item[(i)] $\log|\Delta_K(b;\Xi(b))|\le-\frac29K^3\log b+O_b(K^2)$;
\item[(ii)] $\Delta_K(b;\Xi(b))\ne0$ for infinitely many $K$;
\item[(iii)] $\log|C_K(b)|\le CK^3\log b+O_b(K^2\log^2K)$;
\item[(iv)] $\log|P_K(b,\Xi(b))|\le-(\delta+o(1))K^3\log b$ with $\delta=\frac{19}{18}-C\ge0.004979$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $t=1/b\in(0,1)$, $w=t^2$, $W=1/D_K$.

(i) This is \cite[Proposition~2.3]{KriB}, proved in \cite[Proposition~3.1]{KriL} (and \cite[Proposition~3.1]{Kri26});
the proof uses only that the weights $t^n$ and nodes $w^n$ of $L$ have $|t^n|=t^n$ and $|w|=t^2$, and assumes $t\le(\sqrt5-1)/2$ only to make the constant absolute. We recall it with
$t$-dependent constants, which blow up as $b\to1$. Let $B_j(s)=\prod_{u=1}^j(s-w^{\lceil u/3\rceil})$,
$R_j=\lceil j/3\rceil$ and $a_j=\sum_{u\le j}\lceil u/3\rceil$. The change from $s^j$ to $B_j$ is unitriangular, so
$\Delta_K(b;\Xi(b))=\det[L(B_iB_jW)]$. The operator $\theta(\theta+1)$ at $s_0$ depends on the $2$-jet at $s_0$, and
$B_iB_j$ has a triple zero at $w^m$ for $m<R=\max(R_i,R_j)$, so only the nodes $w^m$ with $m\ge R$ contribute. For
such $s=w^m$ and every root $\varrho$ of $B_j$ we have $|s|\le|\varrho|$, hence $|B_j(s)|\le2^j|w|^{a_j}$ and
$|\theta^uB_j(s)|\le j^u2^j|w|^{a_j}|s|/|w|^{R_j}$ for $u=1,2$. On $|s|\le t^2$,
\[
|W(s)|\le\prod_{a\ge1}(1-t^{2a+2})^{-1},\qquad
\frac{|\theta W(s)|}{|s|\,|W(s)|}\le\sum_{a\ge1}\frac{t^{2a}}{1-t^{2a+2}},
\]
and similarly for $\theta^2W$; these bounds are finite and independent of $K$. Every term of
$\theta(\theta+1)(B_iB_jW)$ contains at least one $\theta$, so it carries a factor $|s|/|w|^R$, and
$\sum_{m\ge R}t^m|w|^{m-R}\le(1-t^2)^{-1}$. Hence $|L(B_iB_jW)|\le\kappa(t)(i+j+1)^24^{i+j}|w|^{a_i+a_j}$. Removing
$|w|^{a_i}$ from row $i$ and column $i$ and applying Hadamard's inequality,
$|\Delta_K|\le|w|^{2\sum_{j<K}a_j}(\kappa(t)(2K)^24^{2K}\sqrt K)^K$, and $2\sum_{j<K}a_j=(K^3+3K^2)/9+O(1)$, $|w|=b^{-2}$.

(ii) This is \cite[Proposition~2.4]{KriB} (\cite[Proposition~6.1]{KriL}). Its proof uses only that $0<|w|<1$, that the
nodes $w^n$ are distinct, that $\mathcal F(z)=L((z-s)^{-1})=\sum_n t^n\,2w^nz/(z-w^n)^3$ has a pole of order three at
every $w^n$ (so it is not rational), and that the points $x_a=w^{-a}$ are distinct and tend to infinity. All of this
holds for every $t\in(0,1)$.

(iii) For $d\ge1$, $\Phi_d(b)=b^{\eu(d)}\prod_{a\mid d}(1-b^{-a})^{\mu(d/a)}$, so
$|\log|\Phi_d(b)|-\eu(d)\log b|\le E_1(b):=\sum_{a\ge1}|\log(1-b^{-a})|<\infty$. By (C) (including $d=1$),
$\log|C_K(b)|\le(CK^3+O(K^2\log^2K))\log b+E_1(b)\,O(K^2\log K)$.

(iv) $\log|P_K(b,\Xi(b))|=-G\log b+\log|C_K(b)|+\log|\Delta_K(b;\Xi(b))|$, and $G/K^3+\frac29\to\frac56+\frac29=\frac{19}{18}$.
The bound $C\le1.0505756$ is \cite[Proposition~6.5(i)]{KriB}.
\end{proof}

% ===========================================================================
\section{The closed unit disk}
% ===========================================================================

\begin{lemma}\label{lem:disk}
For every fixed $X\in\CC$, $\max_{|x|\le1}\pluslog|P_K(x,X)|=O_X(K^2\log^3K)$.
\end{lemma}

\begin{proof}
We follow \cite[\S4]{TH623} and \cite[Lemma~5]{TH644}. Since $P_K(\cdot,X)$ is a polynomial, by the maximum modulus principle it is enough
to bound it on the circle $|x|=R_K:=1+1/K$, where $x$ is neither $0$ nor a root of unity, so that
$P_K=x^{-G}C_K(x)\Delta_K(x;X)$ there. For every integer $m\ge1$,
\begin{equation}\label{eq:sep}
\tfrac1{K+1}=1-R_K^{-1}\le1-R_K^{-m}\le|1-x^{-m}|\le2.
\end{equation}
First, $|x^{-G}|\le1$. Next, $\log|\Phi_d(x)|=\eu(d)\log R_K+\sum_{e\mid d}\mu(d/e)\log|1-x^{-e}|\le\eu(d)/K+
\sigma_0(d)\log(2K+2)$, where $\sigma_0(d)$ is the number of divisors of $d$. Since $b_{K,d}=0$ for $d>2K$ and $b_{K,d}\le A_1K^2/d+3$ by (C),
$\sum_db_{K,d}\sigma_0(d)\ll\sum_{d\le2K}(K^2/d+1)\sigma_0(d)=O(K^2\log^2K)$, and
$\log|C_K(x)|\le\deg C_K/K+O(K^2\log^3K)=O(K^2\log^3K)$.

For the determinant, write $1/D_K=\sum_ac_a(1-s/x_a)^{-1}$ with $c_a=\prod_{c\ne a}(1-x_a/x_c)^{-1}$, and put
$V_{a,0}=\lambda_a(X-S_a)$, $V_{a,j+1}=x_a(V_{a,j}-\nu_j)$. The identity $s^{j+1}/(1-s/x_a)=x_a(s^j/(1-s/x_a)-s^j)$
shows $L_X(s^j/(1-s/x_a))=V_{a,j}$, so the $(i,j)$ entry is $\sum_ac_aV_{a,i+j}$. By \eqref{eq:sep}:
\begin{itemize}
\item $|x_a|=R_K^{2a}\le e^2$ and $|\lambda_a|\le2e$;
\item each factor of $c_a^{-1}$ is $1-x^{-2(c-a)}$ (if $c>a$) or $-x^{2(a-c)}(1-x^{-2(a-c)})$ (if $c<a$), so
$|c_a|\le(K+1)^{K-1}$;
\item $|\nu_k|\le k(k+1)(K+1)\le8K^3$ for $k\le2K-2$, $|\psi_N|\le(K+1)^3$ and $|S_a|\le K(K+1)^3$;
\item hence $|V_{a,k}|\le e^{2k}(|V_{a,0}|+8kK^3)\le e^{4K}O(|X|+K^4)$ for $k\le2K-2$.
\end{itemize}
Every entry is therefore at most $\exp(K\log K+O(K)+\log(1+|X|))$, and Hadamard's inequality gives
$\log|\Delta_K(x;X)|\le K^2\log K+O(K^2)+K\log(1+|X|)$. Adding the three bounds proves the lemma.
\end{proof}

% ===========================================================================
\section{Proofs}
% ===========================================================================

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $F=\QQ(b)$ and suppose $\Xi(b)\in F$. Choose an integer $h\ge1$ with $h\,\Xi(b)\in\cO_F$. By
Lemma~\ref{lem:poly}, $A_K:=h^KP_K(b,\Xi(b))\in\cO_F$. By Proposition~\ref{prop:real}(ii), and since $C_K(b)\ne0$ ($b$ is
not a root of unity), $A_K\ne0$ for infinitely many $K$; for these $K$ the norm $N_{F/\QQ}(A_K)=\prod_\sigma\sigma(A_K)$
is a nonzero integer. As $P_K$ has integer coefficients, $\sigma(A_K)=h^KP_K(\sigma b,\sigma\Xi(b))$. For the embedding
fixing $b$, Proposition~\ref{prop:real}(iv) gives $\log|A_K|\le K\log h-(\delta+o(1))K^3\log b$. Every other
embedding sends $b$ to a conjugate of modulus at most $1$, and $\sigma\Xi(b)$ does not depend on $K$, so
Lemma~\ref{lem:disk} gives $\log|\sigma(A_K)|\le K\log h+o(K^3)$. Hence
$0\le\log|N_{F/\QQ}(A_K)|\le[F:\QQ]K\log h-(\delta+o(1))K^3\log b$, which is negative for large $K$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:Z}]
(i) follows from \eqref{eq:ZXi}, since $\beta-\beta^{-1}\in\QQ(\beta)^\times$. (ii) For an integer $T\ge3$,
$\beta=(T+\sqrt{T^2-4})/2$ is a unit with conjugate $\beta^{-1}\in(0,1)$, hence a Pisot number, and
$\QQ(\beta)=\QQ(\sqrt{T^2-4})$. (iii) Let $\phi=(1+\sqrt5)/2$ and $\beta=\phi^{2a}$. Then $T=\beta+\beta^{-1}=\phi^{2a}+\phi^{-2a}$ is an integer
(a Lucas number) with $T\ge3$, and $T^2-4=(\beta-\beta^{-1})^2=5F_{2a}^2$, so $\QQ(\sqrt{T^2-4})=\QQ(\sqrt5)$. Moreover
$F_{2an}=(\beta^n-\beta^{-n})/\sqrt5=F_{2a}U_n(T)$, so $\sum_nF_{2an}^{-3}=F_{2a}^{-3}Z(T)\notin\QQ(\sqrt5)$ by (ii). Similarly $P_{2n}=((1+\sqrt2)^{2n}-(1-\sqrt2)^{2n})/(2\sqrt2)=2\,U_n(6)$.
\end{proof}

% ===========================================================================
\section{Remarks}
% ===========================================================================

\begin{remark}[Odd-index Fibonacci numbers]
Corollary~\ref{cor:Z} does not cover $\sum_nF_n^{-3}$, which is irrational \cite{Kri26}. Its terms involve
$\phi^{3n}/(\phi^{2n}-(-1)^n)^3$, the kernel of norm $-1$ units, for which no integer-base proof with a saving at
every prime base is known; the transfer above would need one, with cyclotomic cost below $19/18$.
\end{remark}

\begin{remark}[Numerical checks]
We computed $P_K$ symbolically for $K\le12$; in every case $P_K\in\ZZ[x,X]$, and the minimal $x$-adic order of
$C_K(x)c(x)$ equals $G$ for $3\le K\le7$. At $K=8$ and
$b\in\{2,\phi,\phi^2,1+\sqrt2\}$, the plastic number and Lehmer's Salem number, $\log|\Delta_K(b;\Xi(b))|/(K^3\log b)$
lies in $[-0.51,-0.33]$, while $\log|P_K(b,\Xi(b))|/(K^3\log b)$ is still positive ($+0.025$ to
$+0.17$; for $b=2$ the bound first wins near $K=42$ \cite{KriB}), and $\max_{|x|=1}\log|P_K(x,Y)|/(K^2\log K)\approx0.83$ for several $Y$. The scripts
(\texttt{exact\_PK.py}, \texttt{eval\_PK.py}) are in the directory \texttt{anc/} that accompanies this paper.
\end{remark}

\begin{remark}[Effective range]
The error terms depend on $b$ through $E_1(b)$, whose leading term as $b\to1$ is $\pi^2/(6\log b)$. For Salem numbers close to $1$ the
contradiction therefore appears only for very large $K$; for Lehmer's number $E_1(b)\approx8.30$ and $E_1(b)/\log b\approx51$.
\end{remark}

\begin{remark}[Formal verification]
Nothing in this paper is formalised. The integer-base theorem is formalised in Lean~4 \cite{KriB}, and
Lemma~\ref{lem:poly} uses only statements formalised there: (B), and (A) in a form stated pointwise at real $\tau$
(which implies the identity of rational functions, since both sides are rational functions agreeing at infinitely many
points). The formal decay and nonvanishing assume $t\le\phi^{-1}$, so they apply as they stand for $b\ge\phi$, which covers
Corollary~\ref{cor:Z}(ii),(iii). Not formalised: (C) with the constant $1.0505756$ (the formal cost uses $1.055$, still
below $19/18$) and the pointwise bound on $b_{K,d}$; Proposition~\ref{prop:real}(i)--(iv) at non-integer $b$;
Lemma~\ref{lem:disk}; and the norm argument.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}